\documentclass[11pt,a4paper]{article}
\usepackage[margin=21mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\definecolor{ink}{HTML}{123449}
\definecolor{accent}{HTML}{096861}
\usepackage[colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={Counting P-positions and limiting probabilities in the game of Flatten},
pdfauthor={Daniel Cahill}]{hyperref}
\newtheorem{theorem}{Theorem}

\title{\color{ink}\bfseries Counting P-positions and limiting\\probabilities in the game of Flatten}
\author{Daniel Cahill\\Independent researcher, Ireland}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Hida's game of Flatten has a strict threshold for P-positions, expressed
through truncations of the alternating series for $e^{-1}$. The first
group of questions in Section 4 of his paper asks for exact counts of
P-position partitions of an integer, and for several limiting
probabilities. We give all these counts and limits. For every fixed
number $k\geq1$ of parts, the limiting probability is
$\beta_{k+1}^{\,k-1}$, where $\beta_k$ is Hida's threshold parameter.
The same limit holds for partitions with at most $k$ parts.
Both sequences of limits tend to zero as $k\to\infty$, and the
unrestricted probability also tends to zero as the integer tends to
infinity. We use a residual-partition bijection, a mixed-radix
counting squeeze, and elementary global partition bounds, avoiding
any asymptotic formula for unrestricted partitions. The entire
counting and limiting argument, including the legal-move criterion
and the threshold's rational computability, is verified in Lean 4.
\end{abstract}

\section{Statement of the result}
Hida~\cite{hida} introduced a two-player impartial game on integer
partitions, called Flatten. A P-position is a losing position for the
player about to move under normal play. Theorem 1 of that paper gives
a strict threshold for P-positions; its Corollary 2 treats the count
and limiting probability for two parts. We retain those results
and address the first group of enumeration and probability questions
in Section 4 (printed page 11). The separate representation-theoretic
and variant-game questions are not considered here.

For $k\geq1$ put
\[
  \beta_k=(-1)^k(k-1)!
       \left(e^{-1}-\sum_{j=0}^{k-1}\frac{(-1)^j}{j!}\right).
\]
For an integer $r\geq0$, let $p_{\leq k}(r)$ be the number of partitions
of $r$ into at most $k$ positive parts, with the empty partition counted
once for $r=0$. Define $p_{\leq k}(r)=0$ for negative integers $r$.
Write $p(n)$ for the unrestricted partition count. Write $q_k(n)$
for the number of P-positions of size $n$ having exactly $k$ parts,
$Q_{\leq k}(n)=\sum_{j=1}^k q_j(n)$, and
$Q(n)=\sum_{j=1}^n q_j(n)$ for $n\geq1$. For $n,k\geq1$, set
\[
        a_k(n)=\lfloor n\beta_k\rfloor+1,
        \qquad R_k(n)=n-ka_k(n).
\]
The following theorem answers all the specified counting and
probability questions.

\begin{theorem}\label{main}
For every $n,k\geq1$,
\begin{equation}\label{count}
        q_k(n)=p_{\leq k}\bigl(R_k(n)\bigr).
\end{equation}
Consequently $Q_{\leq k}(n)$ and $Q(n)$ are the sums of
\eqref{count} over $1\leq j\leq k$ and $1\leq j\leq n$ respectively.
The function $p_{\leq k}$ is completely determined by
\begin{align}
 p_{\leq0}(r)&=\boldsymbol1_{r=0},\quad r\geq0,\nonumber\\
 p_{\leq k}(r)&=p_{\leq k-1}(r)+p_{\leq k}(r-k)
                       \quad(k\geq1,\ r\geq0).\label{rec}
\end{align}
For every fixed integer $k\geq1$,
\begin{align}
 \lim_{n\to\infty}\frac{q_k(n)}{p_{\leq k}(n-k)}
    &=\beta_{k+1}^{\,k-1},\label{lexact}\\
 \lim_{n\to\infty}\frac{Q_{\leq k}(n)}{p_{\leq k}(n)}
    &=\beta_{k+1}^{\,k-1}.\label{latmost}
\end{align}
The limits in \eqref{lexact} and \eqref{latmost} tend to zero when
$k\to\infty$. Finally,
\begin{equation}\label{lunrestricted}
                    \lim_{n\to\infty}\frac{Q(n)}{p(n)}=0 .
\end{equation}
All instances of the cutoff $a_k(n)$ can be computed exactly using
finite alternating rational bounds.
\end{theorem}

Equation \eqref{lexact} uses the count of partitions with exactly
$k$ parts in its denominator. As usual the ratio is only relevant for
$n\geq k$; assigning any value when its denominator is zero does not
affect the limit. The result holds for the requested fixed $k\geq3$,
and also includes both smaller values. In particular,
$\beta_2=e^{-1}$ and $\beta_3=1-2e^{-1}$, recovering Hida's
two-part probability. The proof does not claim that the original
threshold is new.

\section{The strict threshold and game correspondence}
For completeness, we give the threshold and its exact relation to
the game; this also identifies the model verified in Lean.
From the exponential series,
\[
 \beta_k=\sum_{j=0}^\infty (-1)^j\frac{(k-1)!}{(k+j)!},
 \qquad
 k\beta_k+\beta_{k+1}=1.
\]
The terms decrease strictly for $k\geq1$. The first two terms sum to
$1/(k+1)$, and the next two terms contribute a strictly positive
amount. The first term is $1/k$, and the next two terms contribute
a strictly negative amount. Alternating bounds give
\begin{equation}\label{betabounds}
                \frac1{k+1}<\beta_k<\frac1k .
\end{equation}
No $\beta_k$ can equal $s/n$ for positive $n$ and nonnegative
integer $s$. Indeed, if equality holds, then
$r=n-ks$ satisfies $0<r<s$ by \eqref{betabounds}, and the recurrence
gives $\beta_{k+1}=r/n$. Repetition strictly decreases the positive
integer numerator, a contradiction.

Let $\lambda=(\lambda_1,\ldots,\lambda_k)$ be the nonincreasing
positive part list of a partition of $n$. Put $s=\lambda_k$ and
$r=n-ks$. In Hida's Definition 1 a move to $\mu$ preserves $n$,
increases the length from $k$ to $k'>k$, and obeys:
\begin{enumerate}
\item $\mu_i\leq\lambda_i$ for $1\leq i\leq k$;
\item $\mu_i=s$ for $k\leq i<k'$;
\item if $\mu_{k'}<s$, then every $\mu_i$ with $1\leq i<k'$ equals $s$.
\end{enumerate}
Equivalently, a legal successor has the form
$A\,s^j\,d$ (here $s^j$ denotes a list of $j$ copies of the part
$s$), where $A$ has length $k$, is componentwise at most $\lambda$,
has minimum $s$, and is nonincreasing. The last part satisfies
$1\leq d\leq s$. If $d<s$ then $A=s^k$. This equivalence follows
by taking the first $k$ rows and the rows between them and the last
row; conversely these three blocks give exactly the three
conditions above. The total weight is unchanged.

We verify that the position is P if and only if $s/n>\beta_k$.
The key elementary move structure, also present in Hida's
Lemmas 1--2, is as follows. If $r=0$ no move is possible. If $r>0$,
write $r=js+d$ uniquely with $j=\lfloor(r-1)/s\rfloor$ and
$1\leq d\leq s$. The partition
\[
                 \phi=s^{k+j}d
\]
is a legal move, obtained by taking $A=s^k$. If $0<r\leq s$ then
$j=0$ and $d=r$. In fact this is the unique legal move: a legal move
has positive last part and first $k$ rows at least $s$; an
additional middle copy of $s$ would require residual greater
than $s$. If its last part is strictly smaller than $s$ then
all earlier rows equal $s$ by condition 3. If its last part is $s$,
equality of weights forces the same conclusion.

If $r>s$, then $j\geq1$. Let the residual row list be
$(\lambda_1-s,\ldots,\lambda_k-s)$. Its entries are nonincreasing,
nonnegative, sum to $r$, and end in zero. Greedily retain a total
of $d$ units, taking complete initial rows, at most one partial row,
and zero thereafter. This gives a nonincreasing list $(b_i)$ with
$0\leq b_i\leq\lambda_i-s$, sum $d$, and $b_k=0$. The intermediate
partition
\[
             \psi=(s+b_1,\ldots,s+b_k)s^j
\]
is a legal successor: its length is $k+j$, its last part is $s$,
and its weight is $(k+j)s+d=n$. Its residual is $d\in[1,s]$, so
its unique move is the same partition $\phi$. Thus $\lambda$ has
two successors $\phi$ and $\psi$ of opposite outcomes.

The terminal case satisfies $s/n=1/k>\beta_k$.
For $0<r\leq s$ the unique successor $\phi$ has smallest part $r$
and length $k+1$. The recurrence for $\beta$ gives, using
the strict non-equality established above,
\[
        \frac r n>\beta_{k+1}
        \quad\Longleftrightarrow\quad
        \frac s n<\beta_k.
\]
Hence the threshold predicate flips at that unique move.
For $r>s$, one has $s/n<1/(k+1)<\beta_k$. The two moves $\phi$
and $\psi$ have opposite threshold predicates by the preceding
unique-move case. It follows that one is above its threshold, so
$\lambda$ fails the threshold condition for a P-position.
These cases show that the threshold predicate obeys the exact
normal-play recursion: it is true precisely when it is false
on every reachable successor. Each move increases the length and
preserves the weight $n$, while length is at most $n$.
Induction on $n-k$ proves agreement with the unique game outcome.

\section{Exact enumeration}
For fixed positive $n,k$ the threshold is
\[
     s/n>\beta_k \quad\Longleftrightarrow\quad s\geq a_k(n).
\]
If $R_k(n)<0$, no length-$k$ list can have all its entries at least
$a_k(n)$ while summing to $n$. Otherwise, subtract $a_k(n)$ from
every part of a P-position with $k$ parts. The resulting weakly
decreasing nonnegative list has length $k$ and weight $R_k(n)$.
Removing its trailing zeros gives an arbitrary partition of
$R_k(n)$ into at most $k$ parts. The inverse pads such a partition
with zeros to length $k$ and adds $a_k(n)$ to all entries. This
proves \eqref{count} without restrictions on $n$ or $k$ beyond
positivity. Summing over the disjoint length classes proves the
at-most and unrestricted count formulas.

The same subtraction argument with offset $1$ shows that the
number of ordinary partitions of $n$ with exactly $k$ parts is
$p_{\leq k}(n-k)$. Splitting an at-most-$k$ partition into
those with exactly $k$ parts and those with fewer proves
\eqref{rec}. The recurrence and \eqref{count} are therefore an
explicit algorithm involving only bounded argument reductions
and the cutoffs. The latter are exactly computable: the even and
odd partial sums of the alternating rational series for $\beta_k$
give lower and upper bounds. Since $n\beta_k$ is nonintegral,
sufficiently long partial sums, multiplied by $n$, lie in the same
open interval between consecutive integers. The floors then agree
and give the exact $a_k(n)$. This establishes termination without
a numerical precision assumption.

\section{Fixed-length probability limits}
Fix $k\geq1$ and let $d=k-1$. We establish a sharp leading term for
$p_{\leq k}(r)$ by a finite injection in each direction. Pad the
partition to length $k$, and write its weakly decreasing entries
as $x_1,\ldots,x_k$, with $x_{k+1}=0$. Define consecutive gaps
$y_i=x_i-x_{i+1}$. Then
\[
                  \sum_{i=1}^{k}i y_i=r .
\]
This change of coordinates is bijective, with inverse
$x_i=\sum_{j=i}^k y_j$. The coordinate $y_1$ is uniquely determined
by the other $d$ coordinates, so the count equals the number of
nonnegative integer vectors $(y_2,\ldots,y_k)$ with
$\sum_{i=2}^k i y_i\leq r$.

For each such vector choose independent residues
$0\leq a_i<i$ for $2\leq i\leq k$, making exactly $k!$ choices
(including the empty product for $k=1$). The map
$z_i=i y_i+a_i$ is injective by quotient and remainder. Its image is
contained in the ordinary nonnegative integer vectors with sum at
most $r+S_k$, where $S_k=\sum_{i=2}^k(i-1)=k(k-1)/2$.
Conversely every nonnegative vector with sum at most $r$ is in this
image: division by $i$ gives an allowed weighted vector and residues.
The number of unweighted nonnegative $d$-vectors of sum at most $r$
is $\binom{r+d}{d}$, by adding one slack coordinate and applying
stars and bars. We obtain the exact inequalities
\begin{equation}\label{squeeze}
 \binom{r+d}{d}\ \leq\ k!\,p_{\leq k}(r)\
                 \leq\ \binom{r+S_k+d}{d}.
\end{equation}
For fixed $d$ the binomial coefficient has leading coefficient
$1/d!$ as a polynomial of degree $d$ in $r$. In particular, if
a nonnegative integer sequence $r(n)$ satisfies $r(n)/n\to\alpha$,
then, upon dividing \eqref{squeeze} by $n^d$,
\begin{equation}\label{scale}
 \lim_{n\to\infty}\frac{p_{\leq k}(r(n))}{n^d}
                         =\frac{\alpha^d}{k!d!}.
\end{equation}
For $d=0$ the two binomial coefficients equal one, so this also
includes that case.

The floor estimate gives $a_k(n)/n\to\beta_k$, so
\[
                 R_k(n)/n\longrightarrow
                 1-k\beta_k=\beta_{k+1}>0.
\]
Thus $R_k(n)$ is eventually nonnegative. Substitution in
\eqref{count} and \eqref{scale} gives
\[
  q_k(n)/n^d\to\frac{\beta_{k+1}^{\,d}}{k!d!},
  \qquad
  p_{\leq k}(n-k)/n^d\to\frac1{k!d!}.
\]
Their ratio tends to $\beta_{k+1}^{\,d}$.
For the at-most-$k$ ratio, the contribution from every fixed
length $j<k$, after division by $n^{k-1}$, tends to zero
by \eqref{scale} and the preceding calculation at length $j$.
The sum to length $k$ is finite, and the top degree terms are
exactly those just calculated. Hence \eqref{latmost} follows.
Since $0<\beta_{k+1}<1/(k+1)\leq1/2$, the common limit tends to
zero as $k\to\infty$.

\section{Unrestricted probability}
The fixed-length argument alone does not permit interchanging
the limits in $k$ and $n$. We give a separate uniform bound.
First, a partition of $r$ with at most $k$ parts is specified by
its padded length-$k$ list, each entry between $0$ and $r$:
\begin{equation}\label{padbound}
                       p_{\leq k}(r)\leq(r+1)^k .
\end{equation}
Second, put $h=\lfloor\sqrt r\rfloor$. A partition of $r$ is
specified by the multiplicities of its small parts $1,\ldots,h$,
and the ordered list of its large parts, those at least $h+1$.
There are at most $h$ large parts, since $(h+1)^2>r$. Pad their
list to length $h$ with zeros. Each of the $2h$ stored quantities
lies in $[0,r]$, and the encoding is injective, so
\begin{equation}\label{allupper}
                           p(r)\leq(r+1)^{2h}.
\end{equation}
This holds also for $r=0$.

For $n\geq1$ take
\[
    b=\lfloor n^{1/3}\rfloor+1,\qquad a=\lfloor\sqrt n\rfloor.
\]
When $k\leq b$, equation \eqref{count} and \eqref{padbound} give
$q_k(n)\leq(n+1)^b$ (negative residual gives zero).
If $k>b$ and $R_k(n)\geq0$, the strict lower bound on $\beta_k$
yields
\[
       a_k(n)>\frac{n}{k+1},\qquad R_k(n)<a_k(n),
       \qquad kR_k(n)<n\leq b^3 .
\]
In particular $R_k(n)\leq b^2$. From \eqref{count},
$q_k(n)\leq p(R_k(n))\leq(n+1)^{2b}$ by \eqref{allupper}.
Both ranges yield the uniform bound
\begin{equation}\label{qbound}
                          Q(n)\leq n(n+1)^{2b}.
\end{equation}

For a lower bound on $p(n)$, take any subset of $\{2,\ldots,a\}$,
include its selected elements once as parts, and fill the remaining
weight with ones. The selected elements sum to at most $a^2\leq n$;
the subset is recovered from the parts greater than one. This
injective encoding gives
\begin{equation}\label{plower}
                                p(n)\geq2^{a-1}.
\end{equation}
No estimate for the asymptotic growth rate of $p(n)$ is needed.

Combining \eqref{qbound} and \eqref{plower},
\[
  0\leq\frac{Q(n)}{p(n)}
       \leq \frac{n(n+1)^{2b}}{2^{a-1}} .
\]
The logarithm of the right-hand side is bounded above, for $n\geq1$,
by
\[
    5n^{1/3}(\log 2+\log n)-(\sqrt n-2)\log 2 .
\]
Indeed $b\leq2n^{1/3}$, $a-1\geq\sqrt n-2$, and
$\log(n+1)\leq\log 2+\log n$. Divide this last upper bound by
$\sqrt n$. The positive term is $5(\log 2+\log n)/n^{1/6}$,
which tends to zero. The negative term tends to $-\log 2$,
so the upper bound tends to $-\infty$. Exponentiation and squeezing
prove \eqref{lunrestricted} and complete Theorem~\ref{main}.

\section{Formal verification and scope}
The accompanying Lean 4 project uses natural-number lists for
partitions, with explicit order, positive parts, and total weight.
The literal indexed legal-move predicate is proved equivalent to
the three-block description; normal-play recursion is well-founded.
It is not supplied as an unproved axiom. The exponential series,
strict threshold bounds, irrationality by descent, and terminating
rational bracketing are checked in Lean. Set cardinalities are
finite via actual injections/equivalences; the difference coordinates
and mixed-radix injections prove \eqref{squeeze}. The ordinary
unweighted count is obtained from the Mathlib cardinality theorem
for finite multisets with a slack coordinate. The real limits
follow from exact comparisons and standard real-analysis theorems,
rather than numerical approximations or extrapolation.

The separate \texttt{Audit.lean} file states the expanded source
game and all original counts and limits:
the exact game and threshold, each count, the cutoff algorithm,
the partition recurrence and base, both fixed-length probability
limits and the unrestricted one.
The reproduction project is pinned to official
Lean 4.19.0 and Mathlib v4.19.0~\cite{mathlib}, with exact dependency
revisions, a fresh trust-zero source replay, and recorded axiom
dependencies. All checked statements use only the standard axioms
\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}
or a subset. The proof covers arbitrary positive $n,k$; it does not
assert an answer to the other groups of questions in Hida's Section 4.

\paragraph{Acknowledgement and disclosure.}
The original game, threshold and two-part results are due to
Takanori Hida. Daniel Cahill directed the research. OpenAI AI
assistance was used in developing the counting and asymptotic proofs,
formalization, mathematical checking and manuscript preparation.
The manuscript and formal source are provided for independent review;
the recorded kernel verification is not a claim of journal acceptance.

\end{document}